\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\usepackage[hmargin=30mm,vmargin=29mm,headsep=6mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Contractive automorphisms, Hessian bounds and semitransitive renormings of Lp},
  pdfauthor={Samir Hamad},
  pdfkeywords={Banach spaces, semitransitivity, Lp, Hilbert spaces, second differences}
}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,dt}
\newcommand{\Prop}{\mathcal P}
\newcommand{\K}{\mathbb K}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dual}[1]{\lVert #1\rVert_*}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\dif}{\mathop{}\!d}
\newcommand{\Id}{I}
\newcommand{\ball}{B_X}
\newcommand{\sphere}{S_X}
\newcommand{\nz}{X\setminus\{0\}}

\title[Contractive automorphisms and semitransitive norms]{\large
  Contractive automorphisms, Hessian bounds\\
  and semitransitive renormings of $L_p$}
\author{Samir Hamad}
\date{26 December 2026}


\email{hamad@math.uni-kiel.de}
\begin{document}

\begin{abstract}
Let $X$ be a real or complex Banach space. Suppose that every sufficiently
close pair $x,y$ of unit vectors admits a contraction $T$ with $Tx=y$
and $\norm{I-T}\le\varepsilon$ for a fixed $\varepsilon<1$.
Then $X$ is isomorphic to a Hilbert space. We characterize uniform
micro-semitransitivity by uniform continuity and two-sided bounds for
the Hessian of $\tfrac12\norm{\cdot}^2$. For every $1<p<\infty$ we
construct boundedly semitransitive norms arbitrarily close to the usual
norm of $L_p[0,1]$, with inverse bounds $1+O(|p-2|)$ as $p\to2$.
For $p\ne2$ these give separable semitransitive spaces that are not
isomorphic to Hilbert spaces. We also show that any fixed local
displacement bound greater than one is compatible with such examples.
\end{abstract}
\maketitle

\section{Introduction}

Let $X$ be a nonzero Banach space over $\K=\R$ or $\C$, with closed unit
ball $\ball$ and unit sphere $\sphere$. A norm is \emph{semitransitive}
if for all $x,y\in\sphere$ there is an invertible $T\in\mathcal L_\K(X)$
with $Tx=y$ and $\norm{T}\le1$. It is \emph{boundedly semitransitive}
with bound $K$ if one can also require $\norm{T^{-1}}\le K$ independently
of $x,y$. When the norm is denoted by $N$, we write $\norm{T}_N$ for
the induced operator norm.

For $\varepsilon,\delta>0$ write $\Prop(\varepsilon,\delta)$ for the
condition
\begin{equation}\label{eq:local}
 \begin{gathered}
 x,y\in\sphere,\quad \norm{x-y}\le\delta\\
 \Longrightarrow\quad
 \exists\, T\in\mathcal L_\K(X)\colon\
 Tx=y,\quad \norm T\le1,\quad \norm{I-T}\le\varepsilon .
 \end{gathered}
\end{equation}
For $0<\varepsilon<1$ this is the $(\varepsilon,\delta)$-property of
Becerra Guerrero and Rodr\'iguez Palacios \cite[Definition~2.1]{BR}.
Here $T$ is automatically invertible and $\norm{T^{-1}}\le(1-\varepsilon)^{-1}$.
The norm is \emph{uniformly micro-semitransitive} (UMST) if
\eqref{eq:local} holds for every $\varepsilon>0$ with some
$\delta=\delta(\varepsilon)>0$ \cite[Definition~2.2]{CD}.

F.~Cabello S\'anchez and J.~Cabello S\'anchez \cite[p.~16]{CC}
conjectured a differential characterization of UMST in finite dimensions
and asked whether every separable semitransitive Banach space is
isomorphic to a Hilbert space. The distinction between
$\norm{I-T}$ and $\norm{T^{-1}}$ is decisive for the second question.

Write $F(x)=\tfrac12\norm{x}^2$ and
$\Delta_hF(x)=F(x+h)+F(x-h)-2F(x)$. All derivatives are real
Fr\'echet derivatives. For a real bilinear form $H$ we use
$\norm H=\sup_{u,v\in\ball}|H[u,v]|$.

\begin{theorem}\label{thm:local}
Suppose $\Prop(\varepsilon,\delta)$ holds for some $0<\varepsilon<1$
and $\delta>0$. There exist constants $0<m\le M<\infty$ such that
\begin{equation}\label{eq:two}
  m\norm{h}^2\le\Delta_hF(x)\le M\norm{h}^2\qquad (x,h\in X).
\end{equation}
In particular, $X$ is isomorphic to a Hilbert space over $\K$.
\end{theorem}

\begin{theorem}\label{thm:main}
The norm of $X$ is UMST if and only if $F\in C^2(\nz)$,
the map $x\mapsto H_x=D^2F(x)$ is uniformly continuous
on $\sphere$ in bilinear form norm, and there exist $0<m\le M<\infty$ with
\begin{equation}\label{eq:hessian}
  m\norm{u}^2\le H_x[u,u]\le M\norm{u}^2
  \qquad (x\ne0,\ u\in X).
\end{equation}
\end{theorem}

In finite dimensions the extra uniformity in Theorem~\ref{thm:main}
follows from compactness. Corollary~\ref{cor:finite} gives both
formulations of the conjecture in \cite{CC}.

Put $L_p=L_p([0,1],dt;\K)$. The next theorem answers the
semitransitivity question in \cite{CC} in the negative.

\begin{theorem}\label{thm:lp}
For every $1<p<\infty$ there is a $K_p<\infty$ such that for every
$\eta>0$ there is a boundedly semitransitive norm $N$ on $L_p$ with
bound $K_p$ and
\begin{equation}\label{eq:near}
 \norm f_p\le N(f)\le(1+\eta)\norm f_p\qquad(f\in L_p).
\end{equation}
The bounds may be chosen so that $K_p=1+O(|p-2|)$ as $p\to2$.
\end{theorem}

Indeed, $L_p$ is separable, and if $U$ were an isomorphism onto a
Hilbert space, disjointly supported $L_p$-unit vectors $u_1,\ldots,u_n$
and independent random signs $\epsilon_j$ would give
\[
 n^{2/p}=\mathbb E\Big\|\sum_{j=1}^n\epsilon_j u_j\Big\|_p^2
 \asymp\mathbb E\Big\|\sum_{j=1}^n\epsilon_j Uu_j\Big\|^2
 =\sum_{j=1}^n\norm{Uu_j}^2\asymp n.
\]
The constants are independent of $n$, so $p=2$. Thus for $p\ne2$
\emph{no} equivalent norm on $L_p$ satisfies the hypothesis of
Theorem~\ref{thm:local}. Nevertheless, for any prescribed $K>1$,
Theorem~\ref{thm:lp} provides a non-Hilbertian example with bound $K$
by varying $p$. At $K=1$ the automorphisms are surjective isometries.

\begin{theorem}\label{thm:above}
For every $r>1$ there are $p>2$, an equivalent norm $N$ on $L_p$ and
constants $\delta>0$, $C<\infty$ such that any two $N$-unit vectors
$x,y$ with $N(x-y)\le\delta$ admit an automorphism $S$ satisfying
\[
 Sx=y,\qquad \norm S_N\le1,\qquad
 \norm{I-S}_N<r,\qquad \norm{S^{-1}}_N\le C .
\]
\end{theorem}

For the norms constructed when $p>2$, Proposition~\ref{prop:far}
gives arbitrarily close pairs $x,y$ for which every contractive
automorphism taking $x$ to $y$ satisfies
\[
  \norm{I-T}_N\ge1+\frac{1}{\norm{T^{-1}}_N}.
\]
For such a pair, any $T$ with $\norm{I-T}_N<r$ must satisfy
$\norm{T^{-1}}_N>1/(r-1)$. Thus the local bound in
Theorem~\ref{thm:above} comes at a cost as $r\downarrow1$.

\section{A single local displacement bound}\label{sec:bounds}

We first record how \eqref{eq:local} implies bounded
semitransitivity for $\varepsilon<1$
\cite[Corollary~3.3]{BR}. Given $x,y\in\sphere$, take $f\in S_{X^*}$
with $f(x)=1$ and choose $\sigma\in\{-1,1\}$ with $\re f(\sigma y)\ge0$.
Then $z_t=(1-t)x+t\sigma y$ satisfies
\[
 \norm{z_t}\ge\max\{1-t,2t-1\}\ge\tfrac13\qquad(0\le t\le1).
\]
The path $t\mapsto z_t/\norm{z_t}$ is $12$-Lipschitz. Subdivide it
into $n\ge12/\delta$ equal parameter intervals and compose the $n$
contractions from \eqref{eq:local}, followed by $\sigma I$.
The resulting contraction takes $x$ to $y$ and its inverse has norm
at most $(1-\varepsilon)^{-n}$.

\subsection{Second differences}
For $t>0$ put $Q_t(x,v)=t^{-2}\Delta_{tv}F(x)$.
For fixed $x$, the function $Q_t(x,\cdot)$ is nonnegative, convex and
even, hence nondecreasing along rays. Subdivision gives
\begin{equation}\label{eq:subdivide}
  Q_{nt}(x,v)=\frac{1}{n^2}
  \sum_{j=1-n}^{n-1}(n-|j|)\,Q_t(x+jtv,v)
  \qquad(n=1,2,\ldots).
\end{equation}
Indeed, for $a_j=F(x+jtv)$ the weighted sum of
$a_{j+1}-2a_j+a_{j-1}$ telescopes to $a_n-2a_0+a_{-n}$.
The weights in \eqref{eq:subdivide} sum to one.

\begin{lemma}\label{lem:upper}
Under the hypothesis of Theorem~\ref{thm:local}, put
$\tau=1-\varepsilon$ and $\rho=\min\{1/2,\delta/4\}$. Then
\[
 \Delta_h F(x)\le\frac{32}{\tau^2}\left(1+\frac2\rho\right)\norm h^2
 \qquad(x,h\in X).
\]
\end{lemma}
\begin{proof}
Fix $a>0$. The triangle inequality and $Q_a(x,x)=1$ for $x\in\sphere$
give
\[
 1\le A:=\sup_{x,v\in\sphere}Q_a(x,v)\le1+2/a .
\]
Choose $x,v\in\sphere$ with $Q_a(x,v)>(1+\varepsilon)A/2$.
If $\norm{I-T}\le\varepsilon$, write
\[
 v=\tau\,\frac{Tv}{\tau}
      +\varepsilon\,\frac{v-Tv}{\varepsilon}.
\]
The last quotient lies in $\ball$. Convexity and monotonicity on rays
give
\begin{equation}\label{eq:move}
 \tau Q_a(x,Tv/\tau)\ge Q_a(x,v)-\varepsilon A>\tau A/2.
\end{equation}

For $|s|\le\rho$ set $z_s=x+sv$, $r_s=\norm{z_s}$ and $y_s=z_s/r_s$.
Then $1/2\le r_s\le3/2$ and $\norm{y_s-x}\le2|s|\le\delta$.
Choose a contraction $T_s$ with $T_s y_s=x$ and
$\norm{I-T_s}\le\varepsilon$. Since $F(y_s)=F(x)$,
\begin{equation}\label{eq:transport}
 Q_a(y_s,u)\ge Q_a(x,T_su)\qquad(u\in X).
\end{equation}
For $b=2a/\tau$, homogeneity, \eqref{eq:transport} and \eqref{eq:move}
yield
\[
 Q_b(z_s,v)=\frac{r_s^2\tau^2}{4}\,
 Q_a\left(y_s,\frac{2v}{r_s\tau}\right)
 \ge\frac{\tau^2}{16}Q_a(x,T_sv/\tau)
 \ge\frac{\tau^2 A}{32}.
\]
Choose $n$ such that $(n-1)b\le\rho<nb$. All base points in
\eqref{eq:subdivide} with step $b$ lie on this segment. Hence
\[
 \frac{\tau^2 A}{32}\le Q_{nb}(x,v)\le1+\frac2{nb}\le1+\frac2\rho.
\]
The bound is independent of $a$. For $x,h\ne0$ take
$a=\norm h/\norm x$ and use
$Q_a(x/\norm x,h/\norm h)=\Delta_hF(x)/\norm h^2$.
Finally $\Delta_hF(0)=\norm h^2$.
\end{proof}

\subsection{Duality}
Let $F^*(p)=\tfrac12\dual p^2$ on $X^*$. By
\cite[Theorems~3.11 and~3.14]{BR}, $\Prop(\varepsilon,\delta)$
with $\varepsilon<1$ implies uniform convexity and uniform smoothness,
and $X^*$ satisfies $\Prop(\varepsilon,\delta_*)$ for some $\delta_*>0$.
The case $\dim_\R X=1$ is immediate. To see the dual assertion,
recall that uniform convexity implies reflexivity and strict convexity.
Thus each $f\in S_{X^*}$ has a unique $u_f\in\sphere$ with $f(u_f)=1$.
Since
\[
  \left\|\frac{u_f+u_g}{2}\right\|\ge1-\tfrac12\dual{f-g},
\]
uniform convexity gives $\norm{u_f-u_g}\le\delta$ whenever
$\dual{f-g}$ is sufficiently small. A contraction $T$ with $Tu_g=u_f$
and $\norm{I-T}\le\varepsilon$ satisfies $T^*f=g$ by smoothness,
and $\norm{I-T^*}=\norm{I-T}$.

Apply Lemma~\ref{lem:upper} to $F$ and $F^*$ with constants $M$ and $M_*$.
Choose $p\in X^*$ with $\dual{p}=\norm{x}$ and $p(x)=\norm{x}^2$.
The inequality $F(z)+F^*(q)\ge\re q(z)$ is an equality at $(x,p)$.
Applying it at $(x+h,p+k)$ and $(x-h,p-k)$ gives
\[
  \Delta_hF(x)\ge 2\re k(h)-\Delta_kF^*(p)
               \ge 2\re k(h)-M_*\dual{k}^2.
\]
The supremum over $k\in X^*$ equals $\norm{h}^2/M_*$ by Hahn--Banach.
This proves \eqref{eq:two} with $m=1/M_*$.

\subsection{An equivalent inner product}
Expanding the second differences gives
\begin{equation}\label{eq:par}
 \Delta_{u+v}F(x)+\Delta_{u-v}F(x)
 =2\Delta_u F(x)+\Delta_v F(x+u)+\Delta_v F(x-u).
\end{equation}
Recall that if a continuous even function $q$ with
$q(0)=0$ satisfies the parallelogram law, then
\begin{equation}\label{eq:polar}
 H[u,v]=\tfrac14\bigl(q(u+v)-q(u-v)\bigr)
\end{equation}
is a symmetric real bilinear form and $H[v,v]=q(v)$. Indeed, for fixed
$v$ the right-hand side vanishes at $u=0$ and satisfies the midpoint
identity in $u$, hence is real linear by continuity.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:local}]
For a finite set $E\subset X$ and an integer $n\ge1$, let
\[
 A_{E,n}f=\frac{1}{n^{|E|}}\sum_{k\in\{0,\ldots,n-1\}^{E}}
 f\left(\sum_{u\in E} k_u u\right).
\]
For $u\in E$, cancellation in the $u$-coordinate gives
$|A_{E,n}(f(\cdot+u)-f)|\le 2\norm f_\infty/n$
for every bounded real function $f$ on $X$. The same estimate holds
for translation by $-u$.

Order the pairs $(E,n)$ by inclusion and the usual order on integers.
By \eqref{eq:two} and compactness of
$\prod_{v\in X}[m\norm v^2,M\norm v^2]$, the functions
$v\mapsto A_{E,n}(\Delta_v F)$ have a pointwise convergent subnet.
Its limit $q$ is even and convex. The bound $q(v)\le M\norm v^2$
makes $q$ continuous. For fixed $u,v$, eventually $u\in E$. Thus the two
translates of $\Delta_v F$ in \eqref{eq:par} have the same limiting
average as $\Delta_v F$. We obtain
\[
 q(u+v)+q(u-v)=2q(u)+2q(v),\qquad
 m\norm v^2\le q(v)\le M\norm v^2.
\]
Thus \eqref{eq:polar} gives an equivalent real inner product $H$.
Over $\C$ put
\[
 g(u,v)=\tfrac12\bigl(H[u,v]+H[iu,iv]\bigr),\qquad
 \pair uv=g(u,v)-i g(iu,v).
\]
The identity $g(iu,iv)=g(u,v)$ makes $\pair{\cdot}{\cdot}$ a complex
inner product, linear in the first variable. The induced norm is
equivalent to the original norm and hence complete.
\end{proof}

\begin{remark}
Contractivity enters in \eqref{eq:transport}. If $Sy=x$ for
$x,y\in\sphere$ and $\norm{S}\le1+\tau$, the same argument gives only
\[
  Q_t(x,Sv)\le(1+\tau)^2 Q_t(y,v)
                +\frac{(1+\tau)^2-1}{t^2}.
\]
For instance, given $p\in X^*$ with $\dual{p}=p(y)=1$, the map
$Su=u+p(u)(x-y)$ satisfies $\norm{S-\Id}=\norm{x-y}$ and is invertible
when $\norm{x-y}<1$. The estimate $\norm{S}\le1+\norm{x-y}$ leaves
an error of order $t^{-2}$ for fixed $x\ne y$.
The extension property of an automorphic space imposes no contractivity
requirement. This argument does not show that such a space admits an
equivalent UMST norm.
\end{remark}

\section{Uniform micro-semitransitivity and the Hessian}\label{sec:necessity}

\subsection{Uniform convergence of the second differences}
Suppose $X$ is UMST. Fix $m,M$ as in Theorem~\ref{thm:local} and let
$A_{r,R}=\{x\in X:r\le\norm{x}\le R\}$ for $0<r<R<\infty$.

For $L>0$, any convex function $G$ with $0\le G\le C$ on $(L+1)\ball$
satisfies
\begin{equation}\label{eq:lip}
 |G(u)-G(v)|\le C\norm{u-v}\qquad (u,v\in L\ball).
\end{equation}
For $d=\norm{v-u}>0$ put $w=v+(v-u)/d$. Then
$(1+d)v=u+dw$ and $G(v)-G(u)\le d(G(w)-G(v))\le dC$.
Interchange $u$ and $v$ for the reverse inequality.

\begin{lemma}\label{lem:equicontinuity}
The family $\{Q_t(\cdot,v):t>0,\ v\in\ball\}$ is uniformly equicontinuous
on $A_{r,R}$.
\end{lemma}
\begin{proof}
By \eqref{eq:two} and \eqref{eq:lip},
\begin{equation}\label{eq:step}
 |Q_t(x,u)-Q_t(x,v)|\le M(L+1)^2\norm{u-v}
 \qquad(u,v\in L\ball).
\end{equation}
Let $\varepsilon>0$ and choose $\delta$ as in \eqref{eq:local}.
If $x,y\in\sphere$ and $\norm{x-y}\le\delta$, take a contraction $T$
with $Ty=x$ and $\norm{T-\Id}\le\varepsilon$. For $v\in\ball$,
\[
 Q_t(y,v)\ge Q_t(x,Tv)\ge Q_t(x,v)-4M\varepsilon.
\]
Interchanging $x$ and $y$ proves the assertion on $\sphere$.
For $v\in L\ball$ the same conclusion follows from
$Q_t(x,v)=L^2 Q_{Lt}(x,v/L)$ when $L>0$. Finally,
\[
 Q_t(x,v)=\norm{x}^2 Q_t\bigl(x/\norm{x},v/\norm{x}\bigr).
\]
On $A_{r,R}$ the two arguments on the right are uniformly Lipschitz
in $x$ for $v\in\ball$. The result follows from the sphere estimate,
\eqref{eq:step} with $L=1/r$, and the bound $Q_t(x,u)\le M\norm{u}^2$.
\end{proof}

\begin{lemma}\label{lem:limit}
For $x\ne0$ there is a bounded symmetric real bilinear form $H_x$ such that
\[
  Q_t(x,v)\longrightarrow H_x[v,v]\qquad(t\downarrow0)
\]
uniformly on $A_{r,R}\times\ball$ for every $r,R$. These forms satisfy
\eqref{eq:hessian} and depend uniformly continuously on $x$ on each
$A_{r,R}$.
\end{lemma}
\begin{proof}
Let $\omega$ be a common nondecreasing modulus of continuity from
Lemma~\ref{lem:equicontinuity} on $A_{r/2,2R}$.
For $x\in A_{r,R}$, $v\in\ball$ and $0<t<r/2$, the subdivision
identity \eqref{eq:subdivide} gives
\[
 \left|Q_t(x,v)-Q_{t/n}(x,v)\right|
 \le \frac{1}{n^2}\sum_{j=1-n}^{n-1}(n-|j|)\,
                  \omega(|j|t/n)
 \le \omega(t).
\]
If $0<s\le t$ and $s/t$ is rational, then $s/k=t/n$ for some
positive integers $k,n$. Comparing both quotients with the one at
this common step yields
\[
  |Q_t(x,v)-Q_s(x,v)|\le 2\omega(t).
\]
Continuity in $s>0$ removes the rationality restriction.
Hence $Q_t(x,v)$ converges uniformly on $A_{r,R}\times\ball$.
Denote its limit by $q_x(v)$. Scaling in $v$ gives the limit for
all $v\in X$ and $q_x(av)=a^2q_x(v)$ for $a\in\R$.

Apply \eqref{eq:par} with $tu,tv$ in place of $u,v$ and divide by $t^2$.
Lemma~\ref{lem:equicontinuity} allows the base points $x\pm tu$ to be
replaced by $x$ in the limit. Hence
\[
 q_x(u+v)+q_x(u-v)=2q_x(u)+2q_x(v).
\]
By \eqref{eq:step}, $q_x$ is continuous. Formula~\eqref{eq:polar}
gives a symmetric real bilinear form $H_x$ with $H_x[v,v]=q_x(v)$.
The bounds \eqref{eq:hessian} follow from \eqref{eq:two}.
For $x,y\in A_{r,R}$, polarization gives
\[
 \norm{H_x-H_y}\le 2\sup_{v\in\ball}|q_x(v)-q_y(v)|
                 \le 2\omega(\norm{x-y}).
 \qedhere
\]
\end{proof}

\subsection{Differentiation in operator norm}
\begin{proof}[Proof of necessity in Theorem~\ref{thm:main}]
By Lemma~\ref{lem:limit} it suffices to prove $D^2F(x)=H_x$ for $x\ne0$.
Take $p\in X^*$ with $\dual{p}=\norm{x}$ and
$p(x)=\norm{x}^2$. Set $L_x=\re p$ and
$R_x(h)=F(x+h)-F(x)-L_x(h)$. The supporting inequality
$F(x+h)\ge\re p(x+h)-F^*(p)$ implies
\[
  0\le R_x(h)\le R_x(h)+R_x(-h)=\Delta_hF(x)\le M\norm{h}^2.
\]
In particular $DF(x)=L_x$.

For $\norm{h}<\norm{x}/2$, summing the successive first differences
of $F(x+jh/n)$ gives
\[
 R_x(h)=nR_x(h/n)+\frac{1}{n^2}
       \sum_{j=1}^{n-1}(n-j)\,Q_{1/n}(x+jh/n,h).
\]
The first term is at most $M\norm{h}^2/n$. Lemma~\ref{lem:limit}
and Riemann summation give
\begin{equation}\label{eq:taylor}
 R_x(h)=\int_0^1(1-s)H_{x+sh}[h,h]\dif s
       =\tfrac12 H_x[h,h]+o(\norm{h}^2).
\end{equation}
For $x\in A_{r,R}$ and $\norm{h}<r/2$, the whole segment lies in
$A_{r/2,2R}$. Uniform continuity of $H$ there makes the remainder
uniform in $x$.

To differentiate $DF$ in norm, let $v\in\ball$ and $k=\norm{h}v$.
The identity
\[
 (L_{x+h}-L_x)(k)=R_x(h+k)-R_x(h)-R_{x+h}(k)
\]
and \eqref{eq:taylor} give, uniformly in $v$,
\begin{align*}
 (L_{x+h}-L_x)(k)
 &=H_x[h,k]+\tfrac12(H_x-H_{x+h})[k,k]+o(\norm{h}^2)\\
 &=H_x[h,k]+o(\norm{h}^2).
\end{align*}
Dividing by $\norm{h}$ and taking the supremum over $v\in\ball$ yields
\[
  \norm{DF(x+h)-DF(x)-H_x[h,\cdot]}=o(\norm{h}),
  \qquad D^2F(x)=H_x .
  \qedhere
\]
\end{proof}

\subsection{A contraction on a hyperplane}\label{sec:converse}
We use the following observation both for the converse and for the
renormings of $L_p$. For $x,y\in\sphere$, take norming functionals
$f_x,f_y$ with $\dual{f_x}=f_x(x)=\dual{f_y}=f_y(y)=1$.
Write $E_x=\ker f_x$, $E_y=\ker f_y$ and $(y f_x)z=f_x(z)y$.
In the complex case the kernels are complex hyperplanes.

\begin{lemma}\label{lem:hyper}
Let $V$ be an automorphism with $Vx=\rho y$, $\rho>0$, and $VE_x=E_y$.
For $c>0$ define
\[
 T(ax+h)=ay+cVh\qquad(a\in\K,\ h\in E_x).
\]
Then $T$ is an automorphism and
\begin{equation}\label{eq:inv}
 T=cV+(1-c\rho)y f_x,\qquad
 T^{-1}=c^{-1}V^{-1}+(1-c^{-1}\rho^{-1})x f_y .
\end{equation}
It is contractive if and only if
\begin{equation}\label{eq:hyper}
 \norm{y+cVh}\le\norm{x+h}\qquad(h\in E_x).
\end{equation}
\end{lemma}
\begin{proof}
The decompositions $X=\K x\oplus E_x=\K y\oplus E_y$ give
\eqref{eq:inv}. Necessity follows by taking $a=1$. For $a\ne0$ apply
\eqref{eq:hyper} to $h/a$ and multiply by $|a|$. Continuity gives
the inequality at $a=0$.
\end{proof}

\begin{proof}[Proof of sufficiency in Theorem~\ref{thm:main}]
By \eqref{eq:hessian} and Cauchy--Schwarz,
$\norm{H_x}\le M$ for every $x\ne0$.
For $x\in\sphere$ let $f_x\in X^*$ satisfy $\dual{f_x}=f_x(x)=1$.
Then $\re f_x=DF(x)$ by the supporting inequality. This determines
$f_x$ uniquely, since $\dual{p}=\norm{\re p}$ over either field.
For $x,y\in\sphere$ with $d=\norm{x-y}<1$, the segment $[x,y]$
avoids the origin. Integrating $D^2F$ along it gives
\[
 \dual{f_x-f_y}=\norm{DF(x)-DF(y)}\le Md.
\]

Define $B\in\mathcal L_{\K}(X)$ on $X=\K x\oplus\ker f_x$ by
\[
 B(ax+w)=ay+w-f_y(w)y \qquad(a\in\K,\ w\in\ker f_x).
\]
Then $Bx=y$ and $f_y B=f_x$. For $z=ax+w$ we have
$|a|\le\norm{z}$, $\norm{w}\le2\norm{z}$ and
$(B-\Id)z=a(y-x)+(f_x-f_y)(w)y$. Hence
\[
 b:=\norm{B-\Id}\le d+2\dual{f_x-f_y}\le(1+2M)d.
\]
Take $d$ small enough that $b<1$. Then $B$ is invertible and
$BE_x=E_y$. Let $\omega$ be the modulus of
continuity of $x\mapsto H_x$ on $\sphere$. For $z\ne0$,
\[
 \left\|\frac{Bz}{\norm{Bz}}-\frac{z}{\norm{z}}\right\|\le2b,
 \qquad \norm{H_{Bz}-H_z}\le\omega(2b),
\]
where the second estimate uses $H_{az}=H_z$ for $a>0$. It follows that
\begin{align*}
 |H_{Bz}[Bu,Bu]-H_z[u,u]|
 &\le M\norm{Bu-u}\bigl(\norm{Bu}+\norm{u}\bigr)
              +\omega(2b)\norm{u}^2\\
 &\le \bigl(Mb(2+b)+\omega(2b)\bigr)\norm{u}^2.
\end{align*}
By the lower bound in \eqref{eq:hessian},
\begin{equation}\label{eq:comparison}
 H_{Bz}[Bu,Bu]\le(1+\eta)H_z[u,u],\qquad
 \eta=\frac{Mb(2+b)+\omega(2b)}{m}.
\end{equation}

Fix $w\in\ker f_x$. For $0\le s\le1$ we have
$f_x(x+sw)=f_y(y+sBw)=1$. Both segments avoid the origin, and
$DF(x)w=DF(y)Bw=0$. Taylor's formula and \eqref{eq:comparison} give
\begin{align*}
 F(y+Bw)-F(y)
 &=\int_0^1(1-s)H_{B(x+sw)}[Bw,Bw]\dif s\\
 &\le(1+\eta)\bigl(F(x+w)-F(x)\bigr).
\end{align*}
Put $\lambda=(1+\eta)^{-1}$. Since $F(x)=F(y)$, convexity gives
\[
 F(y+\lambda Bw)\le (1-\lambda)F(y)+\lambda F(y+Bw)\le F(x+w).
\]
Lemma~\ref{lem:hyper} with $V=B$, $\rho=1$ and $c=\lambda$ gives
a contraction $T$ taking $x$ to $y$. By \eqref{eq:inv},
\[
 \norm{I-T}\le\lambda b+2(1-\lambda)\longrightarrow0
 \qquad\text{uniformly as }d\longrightarrow0 .
 \qedhere
\]
\end{proof}

\subsection{Consequences}
For real normed planes, F.~Cabello S\'anchez and J.~Cabello S\'anchez
\cite[Theorem~4.2]{CC} characterized UMST by $C^2$ regularity and
strictly positive curvature of the unit circle. The following
corollary settles their finite-dimensional conjecture and gives the
corresponding complex result.

\begin{corollary}\label{cor:finite}
If $\dim X<\infty$, the following are equivalent.
\begin{enumerate}
\item[\textup{(i)}] The norm of $X$ is UMST.
\item[\textup{(ii)}] $F\in C^2(\nz)$ and $D^2F(x)$ is positive definite
for every $x\ne0$.
\item[\textup{(iii)}] The norms of $X$ and $X^*$ are $C^2$ off the origin.
\end{enumerate}
\end{corollary}

\begin{proof}
Since $H_{ax}=H_x$ for $a>0$, compactness of $\sphere\times\sphere$
and Theorem~\ref{thm:main} give \textup{(i)}$\iff$\textup{(ii)}.
By \cite[Proposition~3.4]{CD}, \textup{(i)} implies that $X^*$ is UMST.
Applying the theorem to both spaces gives \textup{(iii)}.

Assume \textup{(iii)}. Identify $X^*$ isometrically with the real
dual of $X$ by $p\mapsto\re p$, and $X$ with its bidual. For $x\ne0$,
differentiation along the ray through $x$ and the triangle inequality
give $DF(x)x=\norm{x}^2$ and $\norm{DF(x)}\le\norm{x}$. Thus
$p=DF(x)$ satisfies $\dual{p}=\norm{x}$ and $\re p(x)=\norm{x}^2$.
It follows that
$q\mapsto F^*(q)-\re q(x)$ attains its minimum at $p$, so
$DF^*(DF(x))=x$. Differentiation gives
\[
  D^2F^*(DF(x))\,D^2F(x)=\Id,
\]
where the Hessians act as maps into the respective real duals.
Hence $D^2F(x)$ is injective. It is positive semidefinite by convexity
and therefore positive definite.
\end{proof}

\subsection{A non-Euclidean UMST norm}\label{sec:example}
Hughes \cite[Section~5, question~\textup{(3)}]{H} asks whether
an infinite-dimensional UMST norm can fail the parallelogram law.

On real or complex $\ell_2$ define
\[
  N(x)=\bigl(\norm{x}_2^4+|x_1|^4\bigr)^{1/4}.
\]
The embedding $x\mapsto(x,x_1)$ into $\ell_2\oplus_4\K$ shows that
$N$ is a norm, and $\norm{x}_2\le N(x)\le 2^{1/4}\norm{x}_2$.
For $x\ne0$ and $v\in\ell_2$ put
\[
 \begin{aligned}
 a&=\norm{x}_2^2, & b&=|x_1|^2, & r&=(a^2+b^2)^{1/2},\\
 A&=\re\langle x,v\rangle_2, &
 B&=\re(\overline{x_1}v_1), &
 C&=a\norm{v}_2^2+b|v_1|^2 .
 \end{aligned}
\]
Differentiating $F(x)=\tfrac12 N(x)^2=r/2$ twice over $\R$ yields
\begin{align*}
 D^2F(x)[v,v]
 &=\frac{C}{r}+\frac{2(A^2+B^2)}{r}
                -\frac{2(aA+bB)^2}{r^3}\\
 &=\frac{C}{r}+\frac{2(bA-aB)^2}{r^3}.
\end{align*}
Since $b\le a$ and $N(v)^2\le\sqrt2\,\norm{v}_2^2$,
\[
 \tfrac12 N(v)^2 \le \frac{a}{r}\norm{v}_2^2
       \le \frac{C}{r}\le N(v)^2,
 \qquad
 (bA-aB)^2\le r^2(A^2+B^2)\le r^2 C.
\]
Thus $\tfrac12 N(v)^2\le D^2F(x)[v,v]\le3N(v)^2$.
On $N(x)=1$ we have $r=1$, so the diagonal expression is the
restriction of a continuous real polynomial in $(x,v)$. Its derivative
in $x$ is bounded for $\norm{x}_2,\norm{v}_2\le1$. By \eqref{eq:polar}
the Hessian is Lipschitz on the $N$-unit sphere. Theorem~\ref{thm:main}
now shows that $N$ is UMST. For the first two coordinate vectors,
\[
 N(e_1+e_2)^2+N(e_1-e_2)^2=2\sqrt5
 \ne 2\sqrt2+2=2N(e_1)^2+2N(e_2)^2.
\]
Hence $N$ is not induced by an inner product.

\section{Renorming \texorpdfstring{$L_p[0,1]$}{Lp[0,1]}}\label{sec:norm}

\subsection{Duality and the usual norm}
If $X$ is reflexive and smooth, semitransitivity passes to $X^*$,
with the same inverse bound whenever one is available. Indeed, given
$f,g\in S_{X^*}$, choose $x,y\in\sphere$ with $f(x)=g(y)=1$.
If a contractive automorphism satisfies $Ty=x$, then $T^*f=g$ by
uniqueness of the norming functional at $y$, and
$\norm{(T^*)^{-1}}=\norm{T^{-1}}$.

For $1<p<\infty$, the usual norm of $L_p$ is semitransitive only
for $p=2$ (see the question in \cite[p.~23]{C}). For $p>2$ choose
disjointly supported unit vectors $x,h$. If a contraction $T$ takes
$x$ to the constant function $\ind$, then
\[
 1+t^2\norm{Th}_2^2
 =\tfrac12\bigl(\norm{\ind+tTh}_2^2+\norm{\ind-tTh}_2^2\bigr)
 \le(1+t^p)^{2/p}\qquad(t>0).
\]
Indeed $\norm{\cdot}_2\le\norm{\cdot}_p$ and
$\norm{x\pm th}_p^p=1+t^p$. Subtracting $1$, dividing by $t^2$ and letting $t\downarrow0$
gives $Th=0$. Hence $T$ is not invertible.
For $1<p<2$ apply the preceding duality argument. For $p=2$ the
unitary group acts transitively.

\subsection{The norm and the supporting functionals}
Fix $2<p<\infty$, put $s=p-2$, and choose $0<\alpha\le 1/p$.
Let $N$ be the Minkowski functional of
\[
 B=\{f\in L_p:\Phi(f)\le1\},\qquad
 \Phi(f)=\int_0^1 (|f(t)|^2+\alpha)^{p/2}\dd .
\]
This is a closed, convex, balanced body. Indeed,
$\Phi(f)^{1/p}$ is the $L_p$-norm of the Hilbert-valued function
$(f,\sqrt\alpha)$. By Minkowski's inequality in $L_{p/2}$,
\begin{equation}\label{eq:norme}
 \norm f_p^2\le\Phi(f)^{2/p}\le \norm f_p^2+\alpha,\qquad
 \norm f_p\le N(f)\le (1-\alpha)^{-1/2}\norm f_p.
\end{equation}
The sphere is $\{\Phi=1\}$, by continuity and strict increase on
each nonzero ray. In particular for $u=N(f)>0$,
\begin{equation}\label{eq:gauge}
 u^p=\int_0^1(|f|^2+\alpha u^2)^{p/2}\dd .
\end{equation}

For $N(x)=1$, set
\[
 b_x=(|x|^2+\alpha)^{1/2},\qquad
 \ell_x(h)=\int_0^1 b_x^{s} h\overline{x}\dd,\qquad
 E_x=\ker\ell_x .
\]
We use the complex-linear kernel when $\K=\C$. By H\"older's inequality, $\ell_x$ is bounded and
\[
 d_x^2:=\ell_x(x)=1-\alpha\int_0^1 b_x^s\dd\in[1-\alpha,1].
\]
The tangent inequality for the $p$th power of the Euclidean norm,
applied to $(x,\sqrt\alpha)$ and $(z,\sqrt\alpha)$ pointwise, gives
\[
 \Phi(z)\ge\Phi(x)+p\re\ell_x(z-x).
\]
If $N(z)\le1$, then $\re\ell_x(z)\le d_x^2$. Multiplication by a
scalar of modulus one gives $|\ell_x(z)|\le d_x^2$. Consequently
$f_x=\ell_x/d_x^2$ is a norming functional and $N(x+h)\ge1$ for every
$h\in E_x$.

\subsection{A change of measure}
We compare all tangent increments with a single function on $L_p$.
Define
\[
 G_x(t)=\int_0^t b_x(r)^p\,dr,\qquad
 J_x h=(h/b_x)\circ G_x^{-1},\qquad
 D_p(g)=\int_0^1\max\{|g|^2,|g|^p\}\dd.
\]
Since $b_x^p\ge\alpha^{p/2}$ and $\int b_x^p=1$, the map $G_x$
is an increasing homeomorphism of $[0,1]$ carrying $b_x^p\,dt$
to Lebesgue measure. Thus $J_x$ is a surjective linear $L_p$-isometry
with inverse $g\mapsto b_x(g\circ G_x)$. With the pairing
$\pair{g}{v}=\int_0^1 g\overline v\dd$ and $v_x=J_xx$, we have
\begin{equation}\label{eq:charts}
 \pair{J_xh}{v_x}=\ell_x(h),\qquad
 \norm{v_x}_2=d_x,\qquad \norm{v_x}_\infty\le1 .
\end{equation}
In particular $J_xE_x$ is the $L_2$-orthogonal complement of
$v_x$ intersected with $L_p$. The identity
$\norm{J_xh}_2^2=\int b_x^{p-2}|h|^2$ will also be useful.

\begin{lemma}\label{tangent}
There are positive constants $a_p,A_p$ independent of $x,\alpha$
such that for $h\in E_x$,
\begin{equation}\label{eq:increment}
 a_p D_p(J_xh)\le N(x+h)^p-1
 \le \frac{A_p}{1-\alpha p/2}\,D_p(J_xh).
\end{equation}
Both constants may be chosen to be $1+O(p-2)$ as $p\downarrow2$.
\end{lemma}
\begin{proof}
For vectors $a,b$ in a real or complex Hilbert space put
\[
 R_p(a,b)=\norm{a+b}^p-\norm a^p
          -p\norm a^{p-2}\operatorname{Re}\pair{b}{a}.
\]
For $\psi(z)=\norm z^p$ we have $D^2\psi(0)=0$ and, for $z\ne0$,
\[
 D^2\psi(z)[b,b]=p\norm z^s\norm b^2
       +ps\norm z^{s-2}(\re\pair bz)^2.
\]
Taylor's formula gives $pI\le R_p(a,b)\le p(p-1)I$, where
\[
 I=\norm b^2\int_0^1(1-t)\norm{a+tb}^{s}\dd .
\]
We claim that
\begin{equation}\label{eq:Hilbert}
 a_p\max(\norm a,\norm b)^s\norm b^2
 \le R_p(a,b)\le A_p\max(\norm a,\norm b)^s\norm b^2 .
\end{equation}
Indeed, normalize $\max(\norm a,\norm b)=1$. There is $r\in[0,1]$
such that $|t-r|\le\norm{a+tb}\le2$ on $[0,1]$. Take $r=1$
if $\norm a=1$, and $r=\norm a$ if $\norm b=1$. Since
$\int_0^1-\log|t-r|\dd\le1+\log 2$, Jensen's inequality for the
probability measure $2(1-t)\dd$ gives
\[
 e^{-2s(1+\log 2)}
 \le 2\int_0^1(1-t)\norm{a+tb}^s\dd \le 2^s.
\]
Thus $a_p=(p/2)e^{-2s(1+\log 2)}$ and
$A_p=(p(p-1)/2)2^s$ suffice.

Apply \eqref{eq:Hilbert} pointwise with
$a=(x(t),\sqrt\alpha)$ and $b=(h(t),0)$. The linear term integrates
to zero. The integral of $\max(b_x,|h|)^s|h|^2$ equals $D_p(J_xh)$
by substitution. This proves \eqref{eq:increment} with $\Phi(x+h)-1$
in the middle and upper constant $A_p$.

For $u=N(x+h)\ge1$, \eqref{eq:gauge} and H\"older give
\begin{align*}
 0\le u^p-\Phi(x+h)
 &\le \frac{p\alpha}{2}(u^2-1)
   \int_0^1 (|x+h|^2+\alpha u^2)^{s/2}\dd\\
 &\le \frac{p\alpha}{2}(u^2-1)u^{p-2}
 \le \frac{p\alpha}{2}(u^p-1).
\end{align*}
Rearranging gives the two asserted bounds.
\end{proof}

In particular, $N$ is smooth. Indeed, for $h\in E_x$ and $|t|\le1$
we have $D_p(tJ_xh)\le t^2D_p(J_xh)$ for real $t$.
If $\varphi$ is any norming functional at $x$, then
\[
 1+t\re\varphi(h)\le N(x+th)\le1+O_h(t^2).
\]
Both signs of $t$ give $\re\varphi(h)=0$. Over $\C$ apply this also to
$ih$. Thus $\varphi$ vanishes on $E_x$, and $\varphi(x)=1$ gives
$\varphi=f_x$.

\section{Bounded semitransitivity and the inverse bound}\label{sec:reflection}

\subsection{Reflections on \texorpdfstring{$L_2$}{L2}}
Given $L_2$-unit vectors $e,e'$ of $L_\infty$-norm at most $\sqrt2$,
choose $|\theta|=1$ such that $\pair e{\theta e'}$ is real and
nonpositive. Put
\begin{equation}\label{eq:reflection}
 z=\frac{e-\theta e'}{\norm{e-\theta e'}_2},\qquad
 Rg=\overline\theta\bigl(g-2\pair gz z\bigr).
\end{equation}
The denominator is at least $\sqrt2$, so $\norm z_\infty\le2$.
The reflection in $z^\perp$ and multiplication by $\overline\theta$
are unitary on $L_2$. The identity $2\pair ez=\norm{e-\theta e'}_2$
gives $Re=e'$.

\begin{lemma}\label{lem:almost}
For $p>2$ every operator $R$ of the form \eqref{eq:reflection} with
$\norm z_2=1$ and $\norm z_\infty\le2$ satisfies
\begin{equation}\label{eq:ref}
 \norm{Rg-\overline\theta g}_\infty\le4\norm g_2,\qquad
 \norm{R^{\pm1}}_{p\to p}\le5.
\end{equation}
There is a constant $B_p\ge1$ independent of $z,\theta$ such that
\[
 D_p(R^{\pm1}g)\le B_pD_p(g),\qquad
 \norm{R^{\pm1}}_{p\to p}\le B_p^{1/p},\qquad
 B_p=1+O(p-2)\quad(p\downarrow2).
\]
\end{lemma}
\begin{proof}
Cauchy--Schwarz gives the first inequality in \eqref{eq:ref}.
The second follows from $\norm g_2\le\norm g_p$ and the fact that
$R^{-1}$ is the same reflection times $\theta$. In particular,
\[
 D_p(Rg)\le\norm g_2^2+5^p\norm g_p^p\le(1+5^p)D_p(g).
\]
For the sharper estimate assume $0<s=p-2\le1/2$. Let $a=\norm g_2>0$,
$u=g/a$ and $L=\max\{a^2,a^p\}$. For $r\ge0$ define
\[
 b_a(r)=\frac{\max\{1,a^sr^s\}}{\max\{1,a^s\}},\qquad
 E_a(r)=r^2\bigl(b_a(r)-1\bigr).
\]
Then $D_p(g)/L=1+\int_0^1 E_a(|u|)\dd$. The value $b_a(r)$ lies
between $1$ and $r^s$, and $0\le b_a'(r)\le sr^{s-1}$ almost everywhere.
Thus
\[
 |E_a'(r)|\le 2r|r^s-1|+s r^{1+s}\le C s(1+r^2),
\]
where the last bound follows from
$|r^s-1|\le s|\log r|\max\{1,r^s\}$ for $r>0$.
Since $\norm{Ru}_2=\norm u_2=1$ and
$\bigl||Ru|-|u|\bigr|\le4$ almost everywhere, integration gives
\begin{align*}
 \frac{|D_p(Rg)-D_p(g)|}{L}
 &\le\int_0^1 |E_a(|Ru|)-E_a(|u|)|\dd\\
 &\le 4Cs\int_0^1(1+|Ru|^2+|u|^2)\dd=12Cs.
\end{align*}
Now $L\le D_p(g)$, since $\norm g_p\ge a$. The same proof applies to
$R^{-1}$. Finally, dominated convergence gives
$\lim_{b\to\infty}b^{-p}D_p(bg)=\norm g_p^p$. Applying this limit to
$D_p(bR^{\pm1}g)\le B_pD_p(bg)$ gives the operator norm bounds.
\end{proof}

\subsection{Construction on the renormed space}
\begin{proof}[Proof of Theorem~\ref{thm:lp}]
First let $p>2$. Use the norm from Section~\ref{sec:norm} with
$0<\alpha\le\min\{1/p,p-2\}$. For $N(x)=N(y)=1$ apply
\eqref{eq:reflection} to
\[
 e_x=v_x/d_x,\qquad e_y=v_y/d_y .
\]
By \eqref{eq:charts}, these are $L_2$-unit vectors with
$L_\infty$-norm at most $(1-\alpha)^{-1/2}\le\sqrt2$. Set
\[
 V=J_y^{-1}RJ_x,\qquad \rho=d_x/d_y .
\]
Then $Vx=\rho y$ and $VE_x=E_y$. If $D=(1-\alpha)^{-1/2}$,
\eqref{eq:norme} and Lemma~\ref{lem:almost} give
\begin{equation}\label{eq:boundsV}
 \norm{V^{\pm1}}_N\le D B_p^{1/p},\qquad
 D^{-1}\le \rho\le D .
\end{equation}
Choose
\[
 c=\min\left\{1,\sqrt{\frac{a_p(1-\alpha p/2)}{A_p B_p}}\right\}.
\]
Since $D_p(cg)\le c^2D_p(g)$, Lemma~\ref{tangent} gives, for $h\in E_x$,
\begin{align*}
 N(y+cVh)^p-1
 &\le\frac{A_p}{1-\alpha p/2}\,D_p(cRJ_xh)\\
 &\le\frac{A_p B_p c^2}{1-\alpha p/2}\,D_p(J_xh)
 \le N(x+h)^p-1.
\end{align*}
Lemma~\ref{lem:hyper} now gives a contractive automorphism taking
$x$ to $y$, with
\begin{equation}\label{eq:K}
 \norm{T^{-1}}_N
 \le c^{-1}D B_p^{1/p}+\bigl|1-c^{-1}\rho^{-1}\bigr|.
\end{equation}
For fixed $p$, the right-hand side is bounded independently of
$x,y,\alpha$, since $\alpha p/2\le1/2$. For $p\downarrow2$ we have
$\alpha\le p-2$, whence $D,\rho,c^{-1},B_p$ all equal $1+O(p-2)$
uniformly. Hence $\norm{T^{-1}}_N\le1+C(p-2)$ near $2$ with an absolute $C$. Choosing $\alpha$
small enough that $D\le1+\eta$ proves \eqref{eq:near}.

If $1<p<2$, let $q=p/(p-1)>2$. Denote the norm just constructed on
$L_q$ by $N_q$. It is smooth, and the space is reflexive. The duality
argument in Section~\ref{sec:norm} gives the same inverse bound for
$N_q^*$. Under the linear identification
$g\mapsto(h\mapsto\int_0^1 hg\dd)$ of $L_p$ with $L_q^*$,
\[
 \norm{\cdot}_q\le N_q\le D\norm{\cdot}_q
 \quad\Longrightarrow\quad
 \norm{\cdot}_p\le D N_q^*\le D\norm{\cdot}_p .
\]
Rescaling leaves the operator norms unchanged. Since
$q-2=(2-p)/(p-1)$, the asserted rate follows for $p\uparrow2$.
For $p=2$ take the Hilbert norm and $K_2=1$.
\end{proof}

\section{A polynomial example on \texorpdfstring{$L_4$}{L4}}\label{sec:four}

\begin{proposition}\label{prop:four}
The norm $N_0$ on $L_4$ given by
\[
 P(f):=N_0(f)^4=\norm f_4^4+\norm f_2^4
\]
is boundedly semitransitive with bound $19+100\sqrt2$.
The Hessian of $F_0=N_0^2/2$ is positive definite off the origin and
Lipschitz on the unit sphere, but the lower bound in
\eqref{eq:hessian} fails even at a constant unit vector.
\end{proposition}
\begin{proof}
The diagonal embedding into $L_4\oplus_4 L_2$ gives
$\norm f_4\le N_0(f)\le2^{1/4}\norm f_4$.
Take $N_0(x)=1$, $w_x=|x|^2+\norm x_2^2$ and put
$m_x=\int_0^1 w_x^2\dd=1+2\norm x_2^4\in[1,2]$. Here
$2\norm x_2^4\le N_0(x)^4$ by H\"older. Write
\[
 [h,k]_x=\int_0^1 w_x h\bar k\dd,\qquad E_x^0=\{h:[h,x]_x=0\}.
\]
We have $[x,x]_x=1$ and $h\mapsto[h,x]_x$ is norming by
H\"older applied first in each space and then to the two summands.
For $h\in E_x^0$,
\begin{equation}\label{eq:poly}
 \tfrac14([h,h]_x+\norm h_4^4)
 \le N_0(x+h)^4-1\le 10([h,h]_x+\norm h_4^4).
\end{equation}
Indeed, for vectors $a,b$ in a Hilbert space, with
$A=\norm a$, $B=\norm b$, $r=\operatorname{Re}\pair{b}{a}$,
\[
 R_4(a,b)=2A^2B^2+(2r+B^2)^2.
\]
It is at most $10A^2B^2+2B^4$ and at least
$(A^2B^2+B^4)/4$. For the latter bound, weighted Cauchy--Schwarz
gives $B^4\le 3(2r+B^2)^2+6r^2$, and $r^2\le A^2B^2$.
Apply these bounds pointwise and in $L_2$
and use $\norm h_2\le\norm h_4$. The linear terms sum to zero.

Use the change of variables
\[
 G_x(t)=m_x^{-1}\int_0^t w_x(r)^2\,dr,\qquad
 U_xh=(\sqrt{m_x/w_x}\,h)\circ G_x^{-1}.
\]
Substitution gives $\pair{U_xh}{U_xk}=[h,k]_x$ and
$\norm{U_xh}_4=m_x^{1/4}\norm h_4$. The inverse substitution shows
that $U_x$ maps onto $L_4$. The $L_2$-unit vector $U_xx$
has $L_\infty$-norm at most $\sqrt2$. For any $y$ with $N_0(y)=1$,
choose $R$ as in \eqref{eq:reflection} taking $U_xx$ to $U_yy$.
Then $V=U_y^{-1}RU_x$ takes $x$ to $y$, maps $E_x^0$ onto $E_y^0$,
and satisfies
\[
 [Vh,Vh]_y=[h,h]_x,\qquad
 \norm{V^{\pm1}}_{4\to4}\le5\cdot2^{1/4}<6 .
\]
For $c=1/20$ we have $10c^2<1/4$ and $10\cdot6^4 c^4<1/4$.
Thus \eqref{eq:poly} gives $N_0(y+cVh)\le N_0(x+h)$ for $h\in E_x^0$.
By Lemma~\ref{lem:hyper} with $\rho=1$, the resulting contraction satisfies
\[
 \norm{T^{-1}}_{N_0}\le20\norm{V^{-1}}_{N_0}+19
 \le100\sqrt2+19.
\]

For $x\ne0$, write $a=\norm x_4^2$ and $b=\norm x_2^2$. Both are
convex functions of $x$. Applying the chain rule to
$F_0(x)=\tfrac12(a^2+b^2)^{1/2}$ gives
\[
 D^2F_0(x)[h,h]\ge\frac{b}{\sqrt{a^2+b^2}}\norm h_2^2>0
 \qquad(h\ne0).
\]
On $P(x)=1$, the Hessian is the restriction of the polynomial
$\tfrac14 D^2P(x)-\tfrac18 DP(x)\otimes DP(x)$, hence is Lipschitz.
Now set $x=2^{-1/4}\ind$ and, for $0<t<1$, put
\[
 h_t=(t+t^2)^{-1/4}
       \bigl(\ind_{[0,t/2]}-\ind_{(t/2,t]}\bigr).
\]
Then $N_0(h_t)=1$ and $\int_0^1 h_t(s)\,ds=0$. Expanding $P(x+u h_t)$
in the real variable $u$ gives
\[
 D^2F_0(x)[h_t,h_t]=2\sqrt2\,\norm{h_t}_2^2
   =\frac{2\sqrt2\,t}{\sqrt{t+t^2}}\longrightarrow0 .
\]
Thus the pointwise condition in Corollary~\ref{cor:finite}\textup{(ii)}
cannot replace the uniform lower bound in Theorem~\ref{thm:main}
in infinite dimensions.
\end{proof}

\section{Distance from the identity}\label{sec:far}

Return to the norm $N$ of Section~\ref{sec:norm} with $p>2$.

\begin{proposition}\label{prop:far}
Let $x$ be a constant $N$-unit vector and $y$ an essentially unbounded
$N$-unit vector. Every contractive automorphism $T$ taking $x$ to $y$
satisfies
\begin{equation}\label{eq:far}
 \norm{I-T}_N\ge1+\norm{T^{-1}}_N^{-1}.
\end{equation}
Such $y$ can be taken arbitrarily close to $x$.
\end{proposition}
\begin{proof}
First, $f_y T=f_x$ by smoothness, so $TE_x\subseteq E_y$.
For $h\in E_x$ apply Lemma~\ref{tangent} to $th$ and $tTh$.
Since $N(y+tTh)\le N(x+th)$ and
$D_p(tg)/t^2\to\norm g_2^2$ as $t\downarrow0$, we get
\[
 \norm{J_yTh}_2^2=\int b_y^{p-2}|Th|^2
 \le C\int b_x^{p-2}|h|^2=C\norm{J_xh}_2^2.
\]
The limit follows from dominated convergence. Write $h=ax+k$
with $k\in E_x$. Since $Th=ay+Tk$ and $Tk\in E_y$, orthogonality
in \eqref{eq:charts} gives
\[
 \norm{J_y Th}_2^2=|a|^2d_y^2+\norm{J_y Tk}_2^2
 \le \max\{d_y^2/d_x^2,C\}\norm{J_xh}_2^2 .
\]
Since $b_x=1$ and $b_y\ge\sqrt\alpha$, there are constants
$C_0,C_1$ such that
\[
 \norm{Th}_2\le C_0\norm h_2,\qquad
 \norm{\ind_{A_n}Th}_2\le C_1 n^{-1/2}\norm h_2,\qquad
 A_n=\{b_y^{p-2}>n\}.
\]
Each $A_n$ has positive measure. For $p'=p/(p-1)$ let $u_n=|A_n|^{-1/2}\ind_{A_n}$. Then
$\norm{u_n}_2=1$ and $\norm{u_n}_p\norm{u_n}_{p'}=1$. The linear
functionals $\Lambda_n(A)=\pair{Au_n}{u_n}$ on $\mathcal L_\K(L_p)$
satisfy
\[
 |\Lambda_n(A)|\le\norm A_{p\to p}
 \le(1-\alpha)^{-1/2}\norm A_N,\qquad \Lambda_n(I)=1 .
\]
For each fixed integer $j\ge1$ we have
\[
 |\Lambda_n(T^j)|
 \le\norm{\ind_{A_n}T^ju_n}_2
 \le C_1 n^{-1/2}\norm{T^{j-1}u_n}_2
 \le C_1 C_0^{j-1}n^{-1/2}\longrightarrow0 .
\]
Thus $I$ cannot be approximated in operator norm by polynomials in $T$
with zero constant term. In particular $T^{-1}$ does not belong to
the closed unital algebra $\mathcal A$ generated by $T$, since
multiplication by $T$ would give just such an approximation.

Set $m=\norm{T^{-1}}_N^{-1}$. If $\norm{I-T}_N<1+m$, choose
$0<t<m$ with $\norm{I-T}_N<1+t$. The Neumann series for
$(T+tI)^{-1}$ in powers of $(I-T)/(1+t)$ places it in $\mathcal A$.
For all $0\le r\le t$ the operators $T+rI$ are invertible since
$r\norm{T^{-1}}_N<1$. The set of $r$ in this interval for which
$(T+rI)^{-1}\in\mathcal A$ is closed by continuity and relatively
open by another Neumann series. It therefore contains zero, a
contradiction. Finally one can add arbitrarily small multiples of a
fixed unbounded $L_p$ function to $x$ and normalize.
\end{proof}

For these pairs the bound $\norm{T^{-1}}_N\le K$ forces
$\norm{I-T}_N\ge1+1/K$. In particular, as $p\downarrow2$, the
automorphisms supplied by Theorem~\ref{thm:lp} for these pairs have
displacement tending to two, even if $N(x-y)\to0$.

\begin{proof}[Proof of Theorem~\ref{thm:above}]
Let $p>2$ and $0<\alpha\le\min\{1/p,p-2\}$. For $N(x)=1$ write
$P_x=x f_x$. By \eqref{eq:charts},
\[
 J_x(I-P_x)J_x^{-1}g
 =g-\pair g{e_x}e_x
 =\tfrac12(I+R_x)g,\qquad R_x g=g-2\pair g{e_x}e_x .
\]
Lemma~\ref{lem:almost} applies since $\norm{e_x}_\infty\le\sqrt2$.
Consequently
\[
 \gamma_{p,\alpha}:=\sup_{N(x)=1}\norm{I-P_x}_N
 \le\frac{1+B_p^{1/p}}{2\sqrt{1-\alpha}}=1+O(p-2).
\]
Choose $p>2$ sufficiently close to two, then $0<\lambda<1$ and
$\delta>0$ such that $(1+\lambda)\gamma_{p,\alpha}+\delta<r$.
For any $N$-unit vectors $x,y$ with $N(x-y)\le\delta$, take a
contractive automorphism $T$ from the proof of Theorem~\ref{thm:lp}
with $Tx=y$ and $\norm{T^{-1}}_N\le K_p$. Set
\[
 S=T\bigl(P_x+\lambda(I-P_x)\bigr)=(1-\lambda)y f_x+\lambda T.
\]
Both $y f_x$ and $T$ are contractions taking $x$ to $y$, so the same
holds for $S$. Since
\[
 S^{-1}=\bigl(P_x+\lambda^{-1}(I-P_x)\bigr)T^{-1},\qquad
 I-S=(I-\lambda T)(I-P_x)+(x-y)f_x,
\]
we obtain
\[
 \norm{S^{-1}}_N\le (1+2/\lambda)K_p,\qquad
 \norm{I-S}_N\le (1+\lambda)\gamma_{p,\alpha}+N(x-y)<r.
 \qedhere
\]
\end{proof}

\subsection*{The endpoint}
Theorems~\ref{thm:local} and~\ref{thm:above} leave one case undecided.
If $\Prop(1,\delta)$ holds for some $\delta>0$,
must $X$ be isomorphic to a Hilbert space? In \eqref{eq:local} with
$\varepsilon=1$, invertibility is no longer automatic.

\section*{Acknowledgment}
GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to
providing the prompts. The author contributed no original mathematical
work or text.

\end{document}